\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mean sojourn times in discriminatory processor sharing are monotone in the weights}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\file}[1]{\texttt{#1}}

\title[Weights in discriminatory processor sharing]{Mean sojourn times in discriminatory processor sharing are monotone in the weights}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In the M/M/1 queue with discriminatory processor sharing, jobs of $K$ classes are served at the same time, each at a rate
proportional to the weight $g_k$ of its class. We prove that a higher weight of one class makes the stationary mean sojourn
time of every other class strictly longer and its own strictly shorter. Hence every mean holding cost with
$c_1\mu_1\ge\dots\ge c_K\mu_K$ does not grow when the ratios $g_k/g_{k+1}$ grow. For the mean number of jobs this is a
conjecture of B. Kim and J. Kim from 2006. Zixuan He proved it independently in a preprint of 24 December 2026, also for
costs, under the condition that the products $\mu_kg_k$ do not grow with $k$. No such condition is needed here. The proof rests
on a formula for the mean sojourn times in terms of $\exp(-x|L+U-U'|)$, where $U$ and $U'$ are geometric sums as in the
Pollaczek-Khinchine formula and $L$ has a Laplace distribution, and on the unimodality of symmetric convolutions. The same
proof works for the M/G/1 queue with relative priorities, where the next customer is chosen at random according to the
weights. We also derive the formula by counting pairs of bits of work in a busy period. This extends it to all job size
distributions with finite variance.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The queue and the question}

One server works at speed $1$. Jobs of $K$ classes arrive in independent Poisson processes, those of class $k$ at rate
$\lambda_k>0$. The \emph{size} of a job of class $k$, the amount of work that it brings, is exponentially distributed with mean
$1/\mu_k$. Under \emph{discriminatory processor sharing} (DPS), introduced by Kleinrock \cite{Kl67}, every class $k$ has a weight
$g_k>0$, and all jobs are served at the same time: if $N_1,\dots,N_K$ jobs of the classes are present, then every job of class
$k$ is served at rate
\begin{equation}\label{eq:rate}
  \frac{g_k}{g_1N_1+\dots+g_KN_K}.
\end{equation}
A common factor of all weights does not matter. Equal weights give egalitarian processor sharing (PS). Let
$\rho_k=\lambda_k/\mu_k$, and assume that $\rho=\rho_1+\dots+\rho_K<1$, so that the queue has a stationary state. Let $T_k$ be the
mean \emph{sojourn time} of class $k$ in this state, that is, the mean time from the arrival of a job of class $k$ to its
departure. By Little's law the mean number of jobs of class $k$ in the queue is $\E N_k=\lambda_kT_k$.

Suppose that a job of class $k$ costs $c_k\ge0$ per unit of time in the queue. Among all disciplines that do not use the sizes,
the mean cost $\sum_kc_k\E N_k$ is smallest under the $c\mu$ rule, the preemptive priority rule that always serves a job with the
largest value of $c_k\mu_k$, see \cite{BVW}. DPS gives no strict priorities, but the cost should fall when the classes with large
$c_k\mu_k$ get relatively larger weights.

\begin{conjecture}\label{conj:main}
Let $c_1\mu_1\ge c_2\mu_2\ge\dots\ge c_K\mu_K$ with $c_k\ge0$, and let $\alpha$ and $\beta$ be two weight vectors with
\begin{equation}\label{eq:ratios}
  \frac{\alpha_k}{\alpha_{k+1}}\ge\frac{\beta_k}{\beta_{k+1}}\qquad(k=1,\dots,K-1).
\end{equation}
Then the stationary mean cost $\sum_kc_k\E N_k$ under the weights $\alpha$ is at most as large as under the weights $\beta$.
\end{conjecture}

For $c_1=\dots=c_K=1$, that is, for the mean number of jobs in the queue, this is a conjecture of B. Kim and J. Kim
\cite{KK06} from 2006. Verloop, Ayesta and Borst \cite[Conjecture 6.2]{VAB} conjectured much more in 2010: the inequality should
hold, with costs as above, for the means $\E N_k(t)$ at every time $t\ge0$, also for general arrivals and a server of varying
speed, and both for DPS and for generalized processor sharing (GPS), where the share of a class does not depend on the number of
its jobs. This is false: B. Kim, J. Kim and J. Kim \cite{KKK} found counterexamples to the conjecture for all $t$. The stationary
statement for DPS with Poisson arrivals and constant speed is a different and weaker one. It can be true for a queue in which the
inequality fails at some time $t$, see Section~\ref{sec:cost}. B. Kim \cite{K22} stated it again as an open problem in 2022. We
prove it here. Zixuan He \cite{He} proved the conjecture of B. Kim and J. Kim independently, in a preprint that was posted on
24 December 2026.

\subsection{What was known}

Fayolle, Mitrani and Iasnogorodski \cite{FMI} showed that $T_1,\dots,T_K$ solve the linear equations
\begin{equation}\label{eq:FMI}
  T_k\Bigl(1-\sum_{j=1}^K\frac{\lambda_jg_j}{\mu_jg_j+\mu_kg_k}\Bigr)-\sum_{j=1}^K\frac{\lambda_jg_jT_j}{\mu_jg_j+\mu_kg_k}
  =\frac1{\mu_k}\qquad(k=1,\dots,K).
\end{equation}
For two classes the solution is explicit, see \cite[(11)]{AAA}. One sees that $T_1$ falls and $T_2$ grows with $g_1$, and
Conjecture~\ref{conj:main} for $K=2$ follows. In this case Verloop, Ayesta and Borst \cite[Proposition 6.1]{VAB} even compare the
numbers of jobs at all times. For more classes, Avrachenkov, Ayesta, Brown and N\'u\~nez-Queija \cite{AABN}, under an additional
condition, and B. Kim and J. Kim \cite{KK06} compared DPS with PS: if $\mu_1\ge\dots\ge\mu_K$ and $g_1\ge\dots\ge g_K$, then the
mean number of jobs is at most as large as for equal weights. Osipova \cite{Os} proved Conjecture~\ref{conj:main} for
$c_1=\dots=c_K=1$ and weights with $\alpha_1\ge\dots\ge\alpha_K$ and $\beta_1\ge\dots\ge\beta_K$ under the condition that
$\mu_{k+1}/\mu_k\le1-\rho$ for all $k$. Verloop, Ayesta and N\'u\~nez-Queija \cite[Section 7.2]{VAN} proved the corresponding statement
for the heavy traffic limit $\rho\to1$. Izagirre, Ayesta and Verloop \cite{IAV} have an approximation of the mean sojourn time of
class $k$ that falls with $g_k$ and grows with the other weights. Doncel, Ayesta, Brun and Prabhu \cite[page 291]{DABP} say that
the exact mean sojourn times are known to have this property and refer to the survey of Altman, Avrachenkov and Ayesta \cite{AAA}.
There we have found it only for two classes, and we do not know an earlier proof for more classes.

The preprint of Zixuan He \cite{He} treats Conjecture~\ref{conj:main} for any number of classes, under the additional condition
$\mu_1g_1\ge\dots\ge\mu_Kg_K$ for both weight vectors $g=\alpha$ and $g=\beta$. It proves the inequality, and that it is strict if
one of the ratios in \eqref{eq:ratios} grows and the numbers $c_k\mu_k$ are not all equal. This contains the conjecture of
2006 in the form of \cite{Os}, in which $\mu_k$, $\alpha_k$ and $\beta_k$ do not grow with $k$. The proof is a different one: it
follows the cost along a path from $\beta$ to $\alpha$ and uses the adjoint of the equations \eqref{eq:FMI}. We learned of the
preprint only after our proof had been written down. More general here are Theorem~\ref{thm:cost}, which needs no condition on
the products $\mu_kg_k$, Theorem~\ref{thm:weights} for every single class with the formula in Theorem~\ref{thm:formula}, the
queue with relative priorities in Section~\ref{sec:relative}, and the general job sizes in Section~\ref{sec:clock}.

\subsection{Results}

\begin{theorem}\label{thm:weights}
Let $K\ge2$, and let the weight $g_i$ of one class grow while all other weights stay fixed. Then $T_i$ falls strictly, and
$T_l$ grows strictly for every class $l\ne i$.
\end{theorem}

\begin{theorem}\label{thm:cost}
Conjecture~\ref{conj:main} is true. The two costs are equal if and only if $\alpha$ and $\beta$ are proportional or
$c_1\mu_1=\dots=c_K\mu_K$.
\end{theorem}

\begin{corollary}\label{cor:two}
Let $\alpha$ and $\beta$ be two weight vectors that are not proportional. For every class $l$ with the smallest ratio
$\alpha_l/\beta_l$ the time $T_l$ is strictly longer under $\alpha$ than under $\beta$, and for every class $l$ with the
largest ratio it is strictly shorter. In particular, the vector $(T_1,\dots,T_K)$ determines the weights up to a common
factor.
\end{corollary}

Mitrani and Hine \cite[Section 4]{MH} studied which vectors $(T_1,\dots,T_K)$ can be reached with DPS. There the last
statement is used as an obvious one, with the remark that a rigorous proof would need an analytical solution.

The proofs rest on a formula for $T_l$. Let $x_k=\mu_kg_k$. Let $X$ be a random variable that is exponentially distributed with
rate $x_k$ with probability $\rho_k/\rho$, for $k=1,\dots,K$, and let
\begin{equation}\label{eq:U}
  U=X_1+X_2+\dots+X_N,\qquad\PP(N=n)=(1-\rho)\rho^n\quad(n=0,1,2,\dots),
\end{equation}
where $X_1,X_2,\dots$ are independent copies of $X$ and $N$ is independent of them. This is the geometric sum of the
Pollaczek-Khinchine formula: $U$ is distributed like the stationary waiting time in the first-come first-served M/G/1 queue in
which jobs of class $k$ arrive at rate $\lambda_kg_k$ and have exponentially distributed sizes with mean $1/x_k$. Let $U'$ be a
copy of $U$, and let $L_p$ have the Laplace density $\frac{x_p}2e^{-x_p|u|}$ on the real line. The variables $U$, $U'$ and $L_p$
are independent.

\begin{theorem}\label{thm:formula}
For every class $l$
\begin{align}
  T_l&=\frac1{(1-\rho)\mu_l}\,\E e^{-x_lU}+\frac1{(1-\rho)^2}\sum_{p=1}^K\frac{\rho_p}{\mu_p}\,\E e^{-x_l|L_p+U-U'|}
  \label{eq:first}\\
  &=\frac1{(1-\rho)\mu_l}+\frac1{(1-\rho)^2}\sum_{p=1}^K\frac{\rho_p}{\mu_p}\Bigl(1-\frac{g_l}{g_p}\Bigr)
  \E e^{-x_l|L_p+U-U'|}.\label{eq:second}
\end{align}
\end{theorem}

The number $1/((1-\rho)\mu_l)$ is the mean sojourn time of class $l$ under PS. So \eqref{eq:second} shows how far $T_l$ is
from its value for equal weights: classes with a larger weight than $g_l$ make $T_l$ longer, and classes with a smaller weight
make it shorter. In \eqref{eq:first} all terms are positive, and this is the form that we use. The theorem is a new way to write a
known closed form. Fayolle, Mitrani and Iasnogorodski \cite{FMI} expressed the mean sojourn time of a job of given size by the zeros
of the function $R$ in \eqref{eq:R} below, see \cite[Theorem 5]{AAA}. The mean of their formula over the size is the expansion of
\eqref{eq:first} into partial fractions. Its terms have different signs, and it is hard to see how they depend on the weights.

The idea of the proof is this. When $g_i$ grows, the summands of $U$, $U'$ and $L_i$ that belong to class $i$ shrink, and nothing
else changes in \eqref{eq:first}. So $U$ gets smaller, and the first term gets larger. For $|L_p+U-U'|$ this is less clear, because
$U$ and $U'$ have opposite signs. Here it helps that the density of $U$ is decreasing. Then the density of $V=L_p+U-U'$ decreases on
both sides of $0$, and for such a $V$ the mean of $e^{-x|V+w|}$ falls when $w\ge0$ grows.

Section~\ref{sec:relative} treats the M/G/1 queue with relative priorities, whose mean waiting times solve the same equations with
other right sides. Section~\ref{sec:clock} explains where the formula comes from. On a suitable clock the DPS queue is a branching
process, and the sum in \eqref{eq:first} counts pairs of bits of work of the same busy period, sorted by their last common ancestor.
This is a second proof of \eqref{eq:first}, and it works for all job sizes with finite variance (Theorem~\ref{thm:general}).

\section{The equations and the conservation law}\label{sec:equations}

Let
\begin{equation}\label{eq:R}
  R(s)=1-\sum_{k=1}^K\frac{\rho_kx_k}{x_k+s}.
\end{equation}
Since $\lambda_jg_j=\rho_j\mu_jg_j=\rho_jx_j$, the equations \eqref{eq:FMI} can be written as
\begin{equation}\label{eq:system}
  R(x_k)\,T_k=b_k+\sum_{j=1}^K\frac{\rho_jx_jT_j}{x_j+x_k}\qquad(k=1,\dots,K)
\end{equation}
with $x_k=\mu_kg_k$ and $b_k=1/\mu_k$. From here to the end of Section~\ref{sec:weights} we only use that the numbers $x_k$,
$b_k$ and $\rho_k$ are positive and that $\rho=\rho_1+\dots+\rho_K<1$. In Section~\ref{sec:relative} we need other $x_k$ and
$b_k$.

\begin{lemma}\label{lem:system}
The system \eqref{eq:system} has exactly one solution, and it satisfies
\begin{equation}\label{eq:conservation}
  \sum_{k=1}^K\rho_kT_k=B,\qquad B=\frac1{1-\rho}\sum_{k=1}^K\rho_kb_k .
\end{equation}
\end{lemma}

\begin{proof}
Let $M$ be the matrix of the system. Its entry in row $k$ and column $j$ is $-\rho_jx_j/(x_j+x_k)$, and $R(x_k)$ is added to it
if $k=j$. For every $j$
\begin{equation}\label{eq:columns}
  \sum_{k=1}^K\rho_kM_{kj}=\rho_j\Bigl(1-\sum_{k=1}^K\frac{\rho_kx_k}{x_k+x_j}-\sum_{k=1}^K\frac{\rho_kx_j}{x_k+x_j}\Bigr)
  =\rho_j(1-\rho)>0 .
\end{equation}
The entries outside the diagonal are negative. So in every column of the matrix $(\rho_kM_{kj})$ the diagonal entry is larger
than the sum of the absolute values of the others. Such a matrix is invertible, and so $M$ is invertible. If we multiply
\eqref{eq:system} by $\rho_k$ and add over $k$, then by \eqref{eq:columns} we get $(1-\rho)\sum_j\rho_jT_j=\sum_k\rho_kb_k$.
\end{proof}

For DPS, $\rho_kT_k=\E N_k/\mu_k$ is the mean unfinished work of class $k$, because exponential variables have no memory. So
\eqref{eq:conservation} is the well known conservation law for the total unfinished work, see \cite[(21)]{AAA}.

\section{Symmetric unimodal laws}\label{sec:unimodal}

\begin{lemma}\label{lem:U}
For $\operatorname{Re}s\ge0$ we have $|R(s)|\ge1-\rho$ and
\begin{equation}\label{eq:transform}
  \frac1{R(s)}=\frac1{1-\rho}\,\E e^{-sU}.
\end{equation}
The law of $U$ consists of an atom of mass $1-\rho$ at $0$ and a positive, strictly decreasing density on $(0,\infty)$.
\end{lemma}

\begin{proof}
For $\operatorname{Re}s\ge0$ we have $|x_k/(x_k+s)|\le1$. So $1-R(s)=\rho\,\E e^{-sX}$ has absolute value at most $\rho<1$, and
$1/R(s)=\sum_{n\ge0}(\rho\,\E e^{-sX})^n$. This is \eqref{eq:transform}.

Some of the numbers $x_1,\dots,x_K$ can be equal. Let $y_1<\dots<y_m$ be the different values among them, and let $\sigma_i$ be
the sum of all $\rho_k$ with $x_k=y_i$. Then
\[
  R(s)=1-\sum_{i=1}^m\frac{\sigma_iy_i}{y_i+s},\qquad R'(s)=\sum_{i=1}^m\frac{\sigma_iy_i}{(y_i+s)^2}.
\]
So $R$ is a quotient of two polynomials of degree $m$ and has at most $m$ zeros in the complex plane. On the real line $R$ grows
between neighboring poles. It comes from $-\infty$ on the right side of every pole and goes to $+\infty$ on the left side of
every pole. Hence it has a zero in each of the $m-1$ intervals $(-y_{i+1},-y_i)$, and since $R(0)=1-\rho>0$, it has one more in
$(-y_1,0)$. So there are no other zeros, and these are simple. We call them $-r_1,\dots,-r_m$, where $r_j>0$. Since $R(s)\to1$
for $|s|\to\infty$, the partial fractions of $1/R$ are
\begin{equation}\label{eq:partial}
  \frac1{R(s)}=1+\sum_{j=1}^m\frac{d_j}{s+r_j},\qquad d_j=\frac1{R'(-r_j)}>0 .
\end{equation}
The right side is the Laplace transform of the measure that consists of the mass $1$ at $0$ and the density
$\sum_jd_je^{-r_ju}$ on $(0,\infty)$. By \eqref{eq:transform} the law of $U$ is $1-\rho$ times this measure.
\end{proof}

We call a law on the real line \emph{symmetric unimodal} if it is symmetric and consists of an atom at $0$, whose mass may be
$0$, and a density that is a nonincreasing function of $|u|$. The next lemma is due to Wintner \cite{Wi}.

\begin{lemma}\label{lem:wintner}
The convolution of two symmetric unimodal laws is symmetric unimodal.
\end{lemma}

\begin{proof}
A symmetric unimodal law is a mixture of the atom at $0$ and of uniform distributions on intervals $[-h,h]$. Indeed, if its
density is $f(|u|)$, where we can take the nonincreasing function $f$ continuous from the right, then
$f(|u|)=\int_{(0,\infty)}1_{\{|u|<h\}}\,d(-f)(h)$. Mixtures of symmetric unimodal laws are symmetric unimodal, and convolution
with the atom changes nothing. So it is enough to look at the uniform distributions on $[-h,h]$ and $[-h',h']$. The density of their
convolution at $u$ is $\frac1{4hh'}$ times the length of the intersection of $[u-h,u+h]$ and $[-h',h']$, and this is a
nonincreasing function of $|u|$.
\end{proof}

\begin{lemma}\label{lem:V}
The laws of $U-U'$ and of $L_p+U-U'$ are symmetric unimodal, for $p=1,\dots,K$. The density of $L_p+U-U'$ is a strictly
decreasing function of $|u|$.
\end{lemma}

\begin{proof}
Let $f$ be the density of $U$ on $(0,\infty)$. The law of $U-U'$ is symmetric. It has an atom of mass $(1-\rho)^2$ at $0$, and at
$u>0$ it has the density $(1-\rho)f(u)+\int_0^\infty f(u+v)f(v)\,dv$, which decreases with $u$ by Lemma~\ref{lem:U}. The law of
$L_p$ is symmetric unimodal, so by Lemma~\ref{lem:wintner} the law of $L_p+U-U'$ is symmetric unimodal as well. Its density has
two parts. The atom of $U-U'$ contributes $(1-\rho)^2\frac{x_p}2e^{-x_p|u|}$, which is strictly decreasing in $|u|$. The rest is a
multiple of the convolution of two symmetric unimodal laws and hence nonincreasing in $|u|$.
\end{proof}

\section{Proof of the formula}\label{sec:formula}

For $x>0$ let
\begin{equation}\label{eq:a}
  a(x)=\frac1{(1-\rho)^2}\sum_{p=1}^K\rho_pb_p\,\E e^{-x|L_p+U-U'|},\qquad\Psi(t)=\sum_{p=1}^K\rho_pb_p\,\frac{x_p^2}{x_p^2+t^2} .
\end{equation}

\begin{lemma}\label{lem:identity}
For every $x>0$
\begin{gather}
  a(x)=\frac1\pi\int_{-\infty}^\infty\frac x{x^2+t^2}\,\frac{\Psi(t)}{|R(it)|^2}\,dt ,\label{eq:integral}\\
  \sum_{j=1}^K\frac{\rho_jx_j}{x_j+x}\Bigl(a(x_j)+\frac{b_j}{R(x_j)}\Bigr)=R(x)\,a(x).\label{eq:identity}
\end{gather}
\end{lemma}

\begin{proof}
For real $v$ we have $e^{-x|v|}=\frac1\pi\int_{-\infty}^\infty\frac x{x^2+t^2}e^{itv}\,dt$. The characteristic function of $L_p$ is
$x_p^2/(x_p^2+t^2)$. By \eqref{eq:transform} we have $\E e^{itU}=(1-\rho)/R(-it)$, and $R(-it)$ is the complex conjugate of
$R(it)$. So the characteristic function of $U-U'$ is $(1-\rho)^2/|R(it)|^2$. We put $v=L_p+U-U'$ and take expectations. This
gives \eqref{eq:integral}.

Now let $t$ be real. From $\frac1{(x_j+x)(x_j+it)}=\frac1{x-it}\bigl(\frac1{x_j+it}-\frac1{x_j+x}\bigr)$ and
$\sum_j\rho_jx_j/(x_j+s)=1-R(s)$ we get
\[
  \sum_{j=1}^K\frac{\rho_jx_j}{x_j+x}\cdot\frac1{x_j+it}=\frac{R(x)-R(it)}{x-it}.
\]
We take real parts:
\[
  \sum_{j=1}^K\frac{\rho_jx_j}{x_j+x}\cdot\frac{x_j}{x_j^2+t^2}
  =R(x)\,\frac x{x^2+t^2}-\operatorname{Re}\frac{R(it)}{x-it}.
\]
Then we multiply by $\frac1\pi\Psi(t)/|R(it)|^2$ and integrate over $t$. By \eqref{eq:integral} for $x_j$ and for $x$, and since
$|R(it)|^2=R(it)R(-it)$, we obtain
\begin{equation}\label{eq:almost}
  \sum_{j=1}^K\frac{\rho_jx_j}{x_j+x}\,a(x_j)=R(x)\,a(x)-\operatorname{Re}\frac1\pi\int_{-\infty}^\infty h(-it)\,\Psi(t)\,dt,
  \qquad h(s)=\frac1{(x+s)R(s)} .
\end{equation}
The function $h$ is rational. By Lemma~\ref{lem:U} it has no poles with $\operatorname{Re}s\ge0$, and $|s\,h(s)|$ is bounded for
large $|s|$. Therefore the Poisson formula for the half plane $\operatorname{Re}s>0$ holds:
\begin{equation}\label{eq:poisson}
  \frac1\pi\int_{-\infty}^\infty\frac y{y^2+t^2}\,h(-it)\,dt=h(y)\qquad(y>0).
\end{equation}
It follows from the residue theorem: with $s=-it$ the left side is $\frac1{\pi i}$ times the integral of $y\,h(s)/(y^2-s^2)$ over the
imaginary axis, from $-i\infty$ to $i\infty$, and the only pole on the right of the axis is $s=y$, with residue $-h(y)/2$. We apply
\eqref{eq:poisson} with $y=x_p$ to every term of $\Psi$. So the last term in \eqref{eq:almost} without its sign is
\[
  \sum_{p=1}^K\rho_pb_px_p\,h(x_p)=\sum_{p=1}^K\frac{\rho_px_p}{x_p+x}\cdot\frac{b_p}{R(x_p)},
\]
and \eqref{eq:almost} becomes \eqref{eq:identity}.
\end{proof}

\begin{proposition}\label{prop:solution}
The solution of \eqref{eq:system} is
\begin{align}
  T_l&=\frac{b_l}{1-\rho}\,\E e^{-x_lU}+\frac1{(1-\rho)^2}\sum_{p=1}^K\rho_pb_p\,\E e^{-x_l|L_p+U-U'|}\label{eq:solution}\\
  &=\frac{b_l}{1-\rho}+\frac1{(1-\rho)^2}\sum_{p=1}^K\rho_p\Bigl(b_p-\frac{b_lx_l}{x_p}\Bigr)\E e^{-x_l|L_p+U-U'|}.\label{eq:solutiontwo}
\end{align}
\end{proposition}

\begin{proof}
By \eqref{eq:transform} the right side of \eqref{eq:solution} is $b_l/R(x_l)+a(x_l)$. We call this number $\widehat T_l$. For
$x=x_k$ the identity \eqref{eq:identity} says that
\[
  \sum_{j=1}^K\frac{\rho_jx_j\widehat T_j}{x_j+x_k}=R(x_k)\,a(x_k)=R(x_k)\,\widehat T_k-b_k\qquad(k=1,\dots,K).
\]
So $\widehat T_1,\dots,\widehat T_K$ solve the system \eqref{eq:system}, which has only one solution by Lemma~\ref{lem:system}.
This proves \eqref{eq:solution}.

For the right sides $b_k=1/x_k$ the solution of \eqref{eq:system} is $T_k=1/((1-\rho)x_k)$, because
$1-\rho+\sum_j\rho_jx_k/(x_j+x_k)=1-\sum_j\rho_jx_j/(x_j+x_k)=R(x_k)$. So \eqref{eq:solution} for these right sides is
\[
  \frac1{(1-\rho)x_l}=\frac1{(1-\rho)x_l}\,\E e^{-x_lU}+\frac1{(1-\rho)^2}\sum_{p=1}^K\frac{\rho_p}{x_p}\,\E e^{-x_l|L_p+U-U'|}.
\]
We multiply this by $b_lx_l$ and subtract it from \eqref{eq:solution} for the original right sides. This is \eqref{eq:solutiontwo}.
\end{proof}

For $x_k=\mu_kg_k$ and $b_k=1/\mu_k$ this is Theorem~\ref{thm:formula}, because then $b_lx_l/x_p=g_l/(\mu_pg_p)$.

\section{The weight of one class grows}\label{sec:weights}

\begin{lemma}\label{lem:sign}
Let $V$ have a symmetric unimodal law with the density $v(|u|)$ outside $0$. Let $\varphi$ be an even Lipschitz continuous
function on the real line that is continuously differentiable on $(0,\infty)$ with $\varphi'\le0$ there, and put
$\varphi'(0)=0$. Then $\E\varphi'(V+w)\le0$ for every $w\ge0$. If $w>0$, $\varphi'<0$ on $(0,\infty)$, and $v$ is strictly
decreasing, then $\E\varphi'(V+w)<0$.
\end{lemma}

\begin{proof}
Let $e$ be the mass of the atom of $V$ at $0$. Since $\varphi'$ is odd,
\[
  \E\varphi'(V+w)=e\,\varphi'(w)+\int_{-\infty}^\infty\varphi'(u)\,v(|u-w|)\,du
  =e\,\varphi'(w)+\int_0^\infty\varphi'(u)\bigl(v(|u-w|)-v(u+w)\bigr)\,du .
\]
For $u>0$ we have $\varphi'(u)\le0$ and $|u-w|\le u+w$, so $v(|u-w|)\ge v(u+w)$. If $w>0$, then $|u-w|<u+w$.
\end{proof}

So $\E\varphi(V+w)$ does not grow with $w\ge0$. This is the one-dimensional case of an inequality of Anderson \cite{An}.

\begin{proposition}\label{prop:monotone}
Let $K\ge2$, and let $T_1,\dots,T_K$ be the solution of \eqref{eq:system}. If one of the numbers $x_i$ grows while all other $x_k$
and all $b_k$ and $\rho_k$ stay fixed, then $T_i$ falls strictly, and $T_l$ grows strictly for every $l\ne i$.
\end{proposition}

\begin{proof}
Let $l\ne i$. The first term of \eqref{eq:solution} is $b_l/R(x_l)$ by \eqref{eq:transform}, and
$R(x_l)=1-\sum_k\rho_kx_k/(x_k+x_l)$ falls strictly when $x_i$ grows. So the first term grows strictly. Now let
$\varphi(u)=e^{-x_l|u|}$. We show that the derivative of $\E\varphi(L_p+U-U')$ with respect to $x_i$ is positive for every $p$.

\medskip
\emph{Differentiation.} We construct the variables for all values of $x_i$ at once. Let $c_n=k$ with probability $\rho_k/\rho$,
let $e_n$ be exponentially distributed with mean $1$, and put $X_n=e_n/x_{c_n}$. In the same way let $U'$ be the sum of
$e'_n/x_{c'_n}$ for $n\le N'$. Let $L_p=Y_p/x_p$, where $Y_p$ has the density $\frac12e^{-|y|}$. All the variables $N$, $c_n$,
$e_n$, $N'$, $c'_n$, $e'_n$ and $Y_p$ are independent. Let
\[
  Z=L_p+U-U',\qquad A=\sum_{n\le N,\,c_n=i}e_n,\qquad A'=\sum_{n\le N',\,c'_n=i}e'_n .
\]
The derivative of $Z$ with respect to $x_i$ is $-x_i^{-2}(A-A'+[p=i]\,Y_i)$, where $[p=i]$ is $1$ for $p=i$ and $0$ otherwise.
The function $\varphi$ is Lipschitz continuous and has a derivative except at $0$. For every value of $x_i$ we have $Z\ne0$ almost
surely, because $L_p$ has a density. The variables $A$, $A'$ and $|Y_i|$ have finite means. So we can differentiate under the
expectation, by dominated convergence:
\begin{equation}\label{eq:derivative}
  \frac d{dx_i}\,\E\varphi(Z)=-\frac1{x_i^2}\,\E\bigl[(A-A'+[p=i]\,Y_i)\,\varphi'(Z)\bigr].
\end{equation}

\medskip
\emph{The terms with $A$ and $A'$.} If we exchange $U$ with $U'$ and $A$ with $A'$, and replace $Y_p$ by $-Y_p$, then the joint law
stays the same and $Z$ becomes $-Z$. Since $\varphi'$ is odd, we get $\E[A'\varphi'(Z)]=-\E[A\varphi'(Z)]$. So it is enough to look at
$\E[A\varphi'(Z)]$, the sum over $n\ge1$ of the means of $e_n\varphi'(Z)$ on the events $N\ge n$, $c_n=i$. We have
$\PP(N\ge n)=\rho^n$. Given that $N\ge n$, the variables $X_1,\dots,X_n$ are independent copies of $X$, the difference $N-n$ has the
same law as $N$, and so $X_{n+1}+\dots+X_N$ is distributed like $U$ and is independent of $X_1,\dots,X_n$. Moreover, $c_n=i$ has
probability $\rho_i/\rho$. Let $U_1$ and $U_2$ be distributed like $U$, let $e$ be exponentially distributed with mean $1$, and let
these be independent of each other and of $L_p$, $U'$ and the $X_n$. Then
\begin{align}
  \E[A\varphi'(Z)]&=\sum_{n=1}^\infty\rho^n\,\frac{\rho_i}\rho\,\E\Bigl[e\,\varphi'\Bigl(X_1+\dots+X_{n-1}+\frac e{x_i}+U_2+L_p-U'\Bigr)\Bigr]
  \notag\\
  &=\frac{\rho_i}{1-\rho}\,\E\Bigl[e\,\varphi'\Bigl(U_1+\frac e{x_i}+U_2+L_p-U'\Bigr)\Bigr],\label{eq:split}
\end{align}
because $(1-\rho)\rho^{n-1}=\PP(N=n-1)$. By Lemma~\ref{lem:V} the variable $V=L_p+U_2-U'$ has a symmetric unimodal law with a strictly
decreasing density. So Lemma~\ref{lem:sign}, with $w=U_1+e/x_i>0$ for given values of $U_1$ and $e$, shows that
$\E[A\varphi'(Z)]<0$.

\medskip
\emph{The term with $Y_i$.} Let $p=i$. The sign of $Y_i$ is independent of $|Y_i|$, the function $\varphi'$ is odd, and the law of
$U-U'$ is symmetric. Hence
\[
  \E[Y_i\varphi'(Z)]=\E\Bigl[|Y_i|\,\varphi'\Bigl(\frac{|Y_i|}{x_i}+U-U'\Bigr)\Bigr]\le0
\]
by Lemma~\ref{lem:sign} with $V=U-U'$ and $w=|Y_i|/x_i$.

\medskip
So the derivative \eqref{eq:derivative} is $-x_i^{-2}\bigl(2\E[A\varphi'(Z)]+[p=i]\,\E[Y_i\varphi'(Z)]\bigr)>0$ for every $p$ and
every $x_i>0$. We have shown that $T_l$ grows strictly with $x_i$ for every $l\ne i$.

The system \eqref{eq:system} does not change if all $x_k$ are multiplied by the same number. So to multiply $x_i$ by a number
$t>1$ is the same as to divide all other $x_k$ by $t$, one after the other. By what we have shown, each of these steps makes $T_i$
strictly smaller.
\end{proof}

For $x_k=\mu_kg_k$ and $b_k=1/\mu_k$ this is Theorem~\ref{thm:weights}.

\begin{proof}[Proof of Corollary~\ref{cor:two}]
Let $q$ be the smallest of the ratios $\alpha_k/\beta_k$. We divide $\alpha$ by $q$, which changes nothing in the queue. Then
$\alpha_k\ge\beta_k$ for all $k$, with equality exactly for the classes with the smallest ratio, and there is at least one other
class. We get from $\beta$ to $\alpha$ by raising the weights of these other classes, one after the other. By
Theorem~\ref{thm:weights} each step makes $T_l$ strictly longer for the classes $l$ with the smallest ratio. If we exchange
$\alpha$ and $\beta$, we get the statement about the largest ratio.
\end{proof}

\section{The mean cost}\label{sec:cost}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
Let $\kappa_k=c_k\mu_k$ and $B_k=\rho_kT_k=\E N_k/\mu_k$. By \eqref{eq:conservation} the sum $B=B_1+\dots+B_K$ does not depend on
the weights. Let $S_k=B_1+\dots+B_k$. Then
\begin{equation}\label{eq:abel}
  \sum_{k=1}^Kc_k\E N_k=\sum_{k=1}^K\kappa_kB_k=\kappa_KB+\sum_{k=1}^{K-1}(\kappa_k-\kappa_{k+1})\,S_k ,
\end{equation}
and all differences $\kappa_k-\kappa_{k+1}$ are nonnegative. So we have to see what happens to $S_1,\dots,S_{K-1}$ when
$\beta$ is replaced by $\alpha$. By \eqref{eq:ratios} the numbers $t_i=(\alpha_i\beta_{i+1})/(\alpha_{i+1}\beta_i)$ are at least $1$
for $i=1,\dots,K-1$. We start with $\beta$ and do $K-1$ steps. In step $i$ we multiply the weights of the classes $1,\dots,i$ by
$t_i$. In the end the ratios of consecutive weights are those of $\alpha$, so we have reached a multiple of $\alpha$. A step with
$t_i=1$ changes nothing. Consider a step with $t_i>1$, and let $1\le k\le K-1$.

If $k\le i$, we can as well divide the weights of the classes $i+1,\dots,K$ by $t_i$, one after the other. None of these classes is
among $1,\dots,k$. So by Theorem~\ref{thm:weights} each of $B_1,\dots,B_k$ gets strictly smaller, and $S_k$ falls strictly.

If $k>i$, we multiply the weights of the classes $1,\dots,i$ by $t_i$, one after the other. None of them is among $k+1,\dots,K$. So
each of $B_{k+1},\dots,B_K$ gets strictly larger, and $S_k=B-(B_{k+1}+\dots+B_K)$ falls strictly.

This proves the conjecture. If $\alpha$ and $\beta$ are not proportional, then $t_i>1$ for some $i$, and all of
$S_1,\dots,S_{K-1}$ are strictly smaller for $\alpha$ than for $\beta$. By \eqref{eq:abel} the two costs can then be equal only if
$\kappa_1=\dots=\kappa_K$. In this case the cost is $\kappa_KB$ for all weights.
\end{proof}

\subsection*{Strict priorities as a limit}

Let the ratios $g_k/g_{k+1}$ tend to infinity for all $k<K$. By \eqref{eq:conservation} the numbers $T_k$ stay bounded. In
\eqref{eq:system} the quotient $x_j/(x_j+x_k)$ tends to $1$ for $j<k$ and to $0$ for $j>k$, and it is $\frac12$ for $j=k$. So
$T_1,\dots,T_K$ tend to the solution of
\begin{equation}\label{eq:priority}
  (1-\rho_1-\dots-\rho_k)\,T_k=\frac1{\mu_k}+\sum_{j<k}\rho_jT_j\qquad(k=1,\dots,K).
\end{equation}
These are the mean sojourn times under preemptive priorities in the order $1,2,\dots,K$. By Theorem~\ref{thm:cost} the cost does not
grow on the way, so under every weight vector it is at least the cost of the $c\mu$ rule. For a single weight one finds in the same
way: if $g_i\to\infty$, then $T_i$ falls to $1/(\mu_i(1-\rho_i))$, the value for class $i$ alone, and if $g_i\to0$, it grows to
$(1/\mu_i+B)/(1-\rho+\rho_i)$, the value for the lowest priority.

\subsection*{Two examples}

Table~\ref{tab:example} shows exact solutions of \eqref{eq:FMI} for $K=3$, rounded to three decimals. The rates and loads are taken
from \cite[Example 6.3]{VAB}. In the first part only $g_1$ grows, as in Theorem~\ref{thm:weights}. In the second part $g_1/g_2$ and
$g_2/g_3$ grow, as in Theorem~\ref{thm:cost}, down to the limit \eqref{eq:priority}. The last two rows show that the mean number of
jobs is not monotone in the weight of the class in the middle: from $4:2:1$ over $4:16:1$ to $4:100:1$ it first falls and then
grows. There $g_1/g_2$ falls while $g_2/g_3$ grows, and Conjecture~\ref{conj:main} says nothing.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrr}
\toprule
$g_1:g_2:g_3$ & $T_1$ & $T_2$ & $T_3$ & $\E(N_1+N_2+N_3)$\\
\midrule
$1:1:1$ & 5.000 & 10.000 & 20.000 & 9.000\\
$4:1:1$ & 1.938 & 11.130 & 21.932 & 7.792\\
$16:1:1$ & 1.032 & 11.482 & 22.487 & 7.437\\
\midrule
$4:2:1$ & 2.251 & 7.620 & 25.130 & 7.406\\
$25:5:1$ & 1.086 & 5.198 & 28.716 & 6.518\\
$100:10:1$ & 0.850 & 4.177 & 29.973 & 6.259\\
priorities & 0.714 & 3.036 & 31.250 & 6.027\\
\midrule
$4:16:1$ & 3.214 & 2.684 & 29.102 & 7.099\\
$4:100:1$ & 3.673 & 1.665 & 29.662 & 7.152\\
\bottomrule
\end{tabular}
\caption{Mean sojourn times and mean number of jobs for $\mu=(2,1,\frac12)$ and $\rho_1=\rho_2=\rho_3=0.3$.}
\label{tab:example}
\end{table}

The second example shows that the inequality of Conjecture~\ref{conj:main} can fail at a finite time although it holds in the
stationary state. Let $\lambda=(0.01,0.01,0.02)$ and $\mu=(1.02,1.01,0.1)$, and let $3$ jobs of class $1$ and $6$ jobs of class
$2$ be present at time $0$. The mean number of jobs at time $13$ is about $0.4855$ for the weights $(2,1,1)$ and about $0.4864$ for
$(200,1,1)$. In the stationary state it is about $0.2805$ for $(2,1,1)$ and about $0.2793$ for $(200,1,1)$.

\subsection*{Hyperexponential sizes}

Theorem~\ref{thm:weights} also holds if the size of a job of class $k$ is exponentially distributed with rate $\mu_{km}$ with
probability $q_{km}$, for finitely many $m$. We split class $k$ into subclasses with the arrival rates $\lambda_kq_{km}$, the rates
$\mu_{km}$ and the same weight $g_k$. To raise $g_i$ means to raise the weights of all subclasses of class $i$, one after the other,
and each step makes the mean sojourn times of the subclasses of all other classes strictly longer. That $T_i$ falls follows as before.
Theorem~\ref{thm:cost} has no such extension: for two classes, one of them with hyperexponential sizes, the mean number of jobs need not
be monotone in $g_1/g_2$, see \cite[Section 7.2]{VAN}.

\section{Queues with relative priorities}\label{sec:relative}

Now the customers are served one after the other, without interruptions. Customers of class $k$ arrive at rate $\lambda_k$, and their
service times are distributed like a random variable $S_k>0$ with $\E S_k^2<\infty$. Let $\rho_k=\lambda_k\E S_k$ and
$\rho=\rho_1+\dots+\rho_K<1$. Then the mean waiting times are finite. If $n_1,\dots,n_K$ customers of the classes are waiting when a
service ends, the next one is chosen at random, a given customer of class $k$ with probability $g_k/(g_1n_1+\dots+g_Kn_K)$. Haviv and van der Wal
\cite{HW97,HW07} introduced these \emph{relative priorities}. The discipline is also called discriminatory random order of service
\cite{KKK11}. Let $W_k$ be the stationary mean waiting time of class $k$, without the service. By \cite{HW07}, see also
\cite[(5)]{GHV},
\begin{equation}\label{eq:relative}
  W_k=W_0+\sum_{j=1}^K\rho_jW_j\,\frac{g_j}{g_j+g_k}+W_k\sum_{j=1}^K\rho_j\,\frac{g_j}{g_j+g_k},\qquad
  W_0=\frac12\sum_{j=1}^K\lambda_j\E S_j^2 .
\end{equation}
Here is the reason. The remaining service time of the customer in service that an arriving customer finds has the mean $W_0$, where
an idle server counts as $0$. If two customers of the classes $j$ and $k$ wait at the same time, then, given the past, the one of
class $j$ is served first with probability $g_j/(g_j+g_k)$. A customer of class $k$ finds on average $\lambda_jW_j$ waiting
customers of class $j$, and on average $\lambda_jW_k$ more of them arrive while this customer waits. Each of them that is served
first adds a service time with mean $\E S_j$.

The equations \eqref{eq:relative} are the system \eqref{eq:system} with $x_k=g_k$ and $b_k=W_0$ for all $k$. In the next theorem $U$,
$U'$ and $L_p$ are the variables that belong to $x_k=g_k$.

\begin{theorem}\label{thm:relative}
\textup{(a)} Let $K\ge2$. If $g_i$ grows while all other weights stay fixed, then $W_i$ falls strictly, and $W_l$ grows strictly for
every $l\ne i$.

\textup{(b)} Let $c_1/\E S_1\ge\dots\ge c_K/\E S_K$ with $c_k\ge0$, and let the weight vectors $\alpha$ and $\beta$ satisfy
\eqref{eq:ratios}. Then the mean cost $\sum_kc_k\lambda_kW_k$ of the waiting customers under $\alpha$ is at most as large as under
$\beta$.

\textup{(c)} For every class $l$
\[
  W_l=\frac{W_0}{1-\rho}\Bigl(1+\frac1{1-\rho}\sum_{p=1}^K\rho_p\Bigl(1-\frac{g_l}{g_p}\Bigr)\E e^{-g_l|L_p+U-U'|}\Bigr).
\]
\end{theorem}

\begin{proof}
Part (a) is Proposition~\ref{prop:monotone}, and (c) is \eqref{eq:solutiontwo}. For (b) let $\kappa_k=c_k/\E S_k$ and
$B_k=\rho_kW_k$. Then $c_k\lambda_kW_k=\kappa_kB_k$, and we can repeat the proof of Theorem~\ref{thm:cost} with (a) instead of
Theorem~\ref{thm:weights}.
\end{proof}

Here $W_0/(1-\rho)$ is the mean waiting time for equal weights. For two classes the equations \eqref{eq:relative} have an explicit
solution \cite{HW07}. Izagirre, Verloop and Ayesta \cite[Section 6.1]{IVA} proved (b) in the heavy traffic limit $\rho\to1$. For
$c_1=\dots=c_K=1$ they proved it for two classes at every load, and they observed it in numerical examples with three and four
classes. We do not know an earlier proof for more than two classes.

\section{Where the formula comes from}\label{sec:clock}

The variables $U$ and $L_p$ have a meaning in the DPS queue. It leads to a second proof of \eqref{eq:first}, which does not use
\eqref{eq:FMI} and works for all job sizes. So let the size of a job of class $k$ now be distributed like a random variable
$S_k>0$ with $\E S_k^2<\infty$, let $\rho_k=\lambda_k\E S_k$ and $\rho=\rho_1+\dots+\rho_K<1$, and let $T_l(y)$ be the mean
sojourn time of a job of class $l$ with size $y$ that arrives in the stationary state.

\emph{The clock.} During a busy period we use a clock that runs at speed $1/H$, where $H$ is the sum of the weights of all jobs
that are present. By \eqref{eq:rate} a job of class $k$ gets the amount $g_k$ of service per unit of clock time. So if it has the
size $S$, it stays for exactly $S/g_k$ units of clock time, whatever the other jobs do. This change of time is well known for
processor sharing, see \cite{Gr}. A \emph{bit of work} is a job together with a number $a$ between $0$ and its size, and it is
done when the job has received the amount $a$ of service. Bits are measured by $da$. Since the server works at speed $1$, an
integral over the time of a busy period is an integral over the bits of work that are done in it.

\emph{The family tree.} When a job arrives at a busy server, we choose its parent among the jobs that are present, each with a
probability equal to its share of the server. Then the children of class $j$ of a job of size $S$ arrive at the points of a
Poisson process of rate $\lambda_j$ on the bits $[0,S]$ of this job, independently for all jobs and classes. So a busy period is
a branching process that begins with one job. Figure~\ref{fig:tree} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=0.75cm]
\draw[fill=black!10] (0,0) rectangle (5.6,0.45);
\draw[fill=black!10] (1.1,0.95) rectangle (3.3,1.65);
\draw[fill=black!10] (3.9,0.95) rectangle (7.3,1.25);
\draw[fill=black!10] (5.0,1.75) rectangle (6.4,2.4);
\draw[dashed] (1.1,0.45) -- (1.1,0.95);
\draw[dashed] (3.9,0.45) -- (3.9,0.95);
\draw[dashed] (5.0,1.25) -- (5.0,1.75);
\draw[thick] (1.1,0) -- (1.1,0.45);
\draw[thick] (3.9,0) -- (3.9,0.45);
\draw[thick] (2.4,0.95) -- (2.4,1.65);
\draw[thick] (5.9,1.75) -- (5.9,2.4);
\node[below] at (1.1,0) {$a$};
\node[below] at (3.9,0) {$a'$};
\node[right] at (2.4,1.3) {$w$};
\node[right] at (5.9,2.07) {$w'$};
\draw[<->] (1.1,1.9) -- (2.4,1.9);
\node[above] at (1.75,1.9) {$U$};
\draw[<->] (3.9,2.65) -- (5.9,2.65);
\node[above] at (4.9,2.65) {$U'$};
\draw[<->] (1.1,-0.7) -- (3.9,-0.7);
\node[below] at (2.5,-0.7) {$|L_p|$};
\draw[->] (-0.3,-1.5) -- (7.9,-1.5);
\node[right] at (7.9,-1.5) {clock};
\end{tikzpicture}
\caption{Four jobs of a busy period. The width of a job is its size divided by its weight, the height is its weight, and the
area is its size. Dashed lines lead to the children. The lowest job is the last common ancestor of the jobs with the bits $w$
and $w'$.}
\label{fig:tree}
\end{figure}

\emph{The meaning of $U$.} Let $dw$ be a small set of bits of some job. On average $\lambda_j\,dw$ children of class $j$ arrive
at $dw$. With a delay between $u$ and $u+du$ on the clock such a child gets the service $g_j\,du$ if $S_j>g_ju$, and nothing
otherwise. So the mean work on the children of $dw$ with this delay is $\rho\,\PP(X\in du)\,dw$, if $X$ now has the density
\begin{equation}\label{eq:X}
  \frac1\rho\sum_{j=1}^K\lambda_jg_j\,\PP(S_j>g_ju)\qquad(u>0).
\end{equation}
For exponential sizes this is the variable $X$ of Section 1. By induction the $n$th generation of descendants contributes
$\rho^n\,\PP(X_1+\dots+X_n\in du)\,dw$, where $dw$ itself is the case $n=0$. We sum over $n$ and use \eqref{eq:U}: the mean work
on $dw$ and its descendants with a delay in $J\subset[0,\infty)$ is
\begin{equation}\label{eq:progeny}
  \frac1{1-\rho}\,\PP(U\in J)\,dw .
\end{equation}

\emph{The sojourn time.} A job of class $l$ and size $y$ arrives in the stationary state. It stays for $v=y/g_l$ units of clock
time, and its sojourn time is the work that the server does meanwhile. By \eqref{eq:progeny} the work on the job itself and on
its descendants has the mean
\[
  \int_0^y\frac1{1-\rho}\,\PP\Bigl(U\le v-\frac a{g_l}\Bigr)\,da=\frac{g_l}{1-\rho}\,\E(v-U)^+,\qquad z^+=\max(z,0).
\]
The rest is work on the jobs that are present at the arrival and on their descendants. For any state of the queue let $\Phi$ be the
mean work of this kind in the next $v$ units of clock time. On the clock the new job has no influence on it, and Poisson arrivals
see the stationary state. So the mean of the rest is the stationary mean of $\Phi$. This is the mean integral of $\Phi$ over a
cycle, a busy period and the idle period after it, divided by the mean length $\E C$ of a cycle. We replace the integral over the
time of the busy period by the integral over its bits $w$. So the mean of the rest is $1/\E C$ times the mean measure of all pairs
$(w,w')$ of bits of the same busy period for which $w'$ is done at most $v$ units of clock time after $w$. By symmetry it is
$1/(2\,\E C)$ times the mean measure of all pairs whose clock times differ by at most $v$.

\emph{The meaning of $L_p$.} Take a pair $(w,w')$, and let $b$ be the last common ancestor of the two jobs, where every job is an
ancestor of itself. Let $b$ have class $p$ and size $S$. Then $w$ is a bit $a$ of $b$ or descends from it, and $w'$ belongs in the
same way to a bit $a'$. We can neglect the case $a=a'$: it occurs only if $w$ or $w'$ is the bit $a$ itself or if two children
arrive at the same bit, because no child of $b$ is a common ancestor. The descendants of disjoint sets of bits of $b$ are
independent, and they do not depend on what happened before $b$ arrived. So by \eqref{eq:progeny} the mean measure of the pairs
with the last common ancestor $b$ whose clock times differ by at most $v$ is, for given $S$,
\[
  \int_0^S\!\!\int_0^S\frac1{(1-\rho)^2}\,\PP\Bigl(\Bigl|\frac{a-a'}{g_p}+U-U'\Bigr|\le v\Bigr)\,da\,da' .
\]
Here $a-a'$ lies between $u$ and $u+du$ on a set of measure $(S-|u|)^+du$. On average $\lambda_p\E C$ jobs of class $p$ arrive in
a cycle. So we have proved \eqref{eq:general}.

\begin{theorem}\label{thm:general}
Let $U$ and $U'$ be independent and defined by \eqref{eq:U} and \eqref{eq:X}, and let $L_p=\Lambda_p/g_p$ be independent of them, where
$\Lambda_p$ has the density $\E(S_p-|u|)^+/\E S_p^2$ on the real line. Then for every class $l$ and every $y>0$
\begin{align}
  T_l(y)&=\frac{g_l}{1-\rho}\,\E\Bigl(\frac y{g_l}-U\Bigr)^++\frac1{(1-\rho)^2}\sum_{p=1}^K\frac{\lambda_p\E S_p^2}2\,
  \PP\Bigl(|L_p+U-U'|\le\frac y{g_l}\Bigr)\label{eq:general}\\
  &=\frac y{1-\rho}+\frac1{(1-\rho)^2}\sum_{p=1}^K\frac{\lambda_p\E S_p^2}2\Bigl(1-\frac{g_l}{g_p}\Bigr)
  \PP\Bigl(|L_p+U-U'|\le\frac y{g_l}\Bigr).\label{eq:generaltwo}
\end{align}
\end{theorem}

The second formula follows from the first one as in the proof of Proposition~\ref{prop:solution}. We compare with the PS queue in
which jobs of class $k$ arrive at rate $\lambda_kg_k$, have sizes distributed like $S_k/g_k$, and have the weight $1$. It has the
same $\rho_k$, $U$, $U'$ and $L_p$, and the mean sojourn time of a job of size $v=y/g_l$ is $v/(1-\rho)$ for all distributions of
the sizes \cite{SNO}. We multiply \eqref{eq:general} for this queue by $g_l$ and subtract it from \eqref{eq:general} for the
original one.

For exponential sizes $\Lambda_p$ has the density $\frac{\mu_p}2e^{-\mu_p|u|}$. So $L_p$ is the variable of Section 1, and
\eqref{eq:first} is the mean of \eqref{eq:general} over the size $y=S_l$. Fayolle, Mitrani and Iasnogorodski \cite{FMI} described
$T_l(y)$ by integro-differential equations. According to \cite[Section 2]{IAV} a solution in closed form was known only for
exponential sizes, and we have not found Theorem~\ref{thm:general} in the literature. If $y\to\infty$, the probabilities tend to
$1$, and \eqref{eq:generaltwo} gives a theorem of Avrachenkov, Ayesta, Brown and N\'u\~nez-Queija \cite[Theorem 3]{AABN}: the
difference $T_l(y)-y/(1-\rho)$ tends to $\frac1{2(1-\rho)^2}\sum_p\lambda_p(1-g_l/g_p)\E S_p^2$.

\section{Programs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files. They need no other packages and run for less than a minute each.
The program \file{verify.py} solves \eqref{eq:FMI} and \eqref{eq:relative} without rounding for $600$ random queues with $2$ to $6$
classes and checks Theorems~\ref{thm:weights}, \ref{thm:cost} and~\ref{thm:relative} and Corollary~\ref{cor:two} on the results. It
compares Proposition~\ref{prop:solution} with exact solutions, and it recomputes Table~\ref{tab:example}, whose exact values are in
\file{example.json}. The program \file{second\_check.py} shares no code with the first one and does not use the equations. It
computes the behavior of a few queues of each kind from their transition rates and compares it with
Proposition~\ref{prop:solution}, with Theorem~\ref{thm:general} and with the second example in Section~\ref{sec:cost}. It also
compares Theorem~\ref{thm:general} with \cite[Theorem 5]{AAA}. Further programs, written separately and not included, tested
Theorems~\ref{thm:weights} and~\ref{thm:cost} on $77812$ queues and Proposition~\ref{prop:monotone} with arbitrary right sides on
$28766$ pairs of vectors $(x_1,\dots,x_K)$, without rounding, and found no exception. No computation is used in the proofs.

\section{Open questions}\label{sec:questions}

\emph{Other job sizes.} Does Theorem~\ref{thm:weights} hold for all distributions of the sizes? With \eqref{eq:general} instead of
\eqref{eq:solution} the argument of Section~\ref{sec:weights} works, even for every fixed size $y$, whenever the density of $U$ is
decreasing. By a theorem of Shanthikumar \cite{Sh} this is so if the sizes of all classes have decreasing failure rates. For
constant sizes the density is not decreasing. We do not know the answer even for two classes. In a numerical test with $66000$
random queues with two or three classes, in which the sizes were sums of at most $40$ independent exponential variables with equal
means, we found no exception for the mean sojourn times of the classes.

\emph{Generalized processor sharing.} Is the stationary form of the conjecture of Verloop, Ayesta and Borst true for GPS? There we
know neither linear equations for the $T_k$ nor a branching process as in Section~\ref{sec:clock}.

\emph{Higher moments.} For two classes the number of jobs of class $1$ is stochastically decreasing in $g_1$
\cite[Proposition 6.1]{VAB}. Is the stationary number $N_l$ for more classes stochastically monotone in every weight? The second
moments solve linear equations \cite{RS96,KK04}, but we do not know a formula in which one can follow the weights as in
\eqref{eq:first}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}